\documentclass[12pt,bezier]{article}
\usepackage{times}
\usepackage{booktabs}
\usepackage{pifont}
\usepackage{floatrow}
\usepackage{caption}
\usepackage{mathrsfs}
\usepackage[fleqn]{amsmath}
\usepackage{amsfonts,amsthm,amssymb,mathrsfs,bbding}
\usepackage{txfonts}
\usepackage{graphics,multicol}
\usepackage{graphicx}
\usepackage{color}
\usepackage{amssymb}
\usepackage{caption}
\usepackage{cite}
\usepackage{latexsym,bm}
\usepackage{indentfirst}
\usepackage{color}
\usepackage[colorlinks=true,anchorcolor=blue,filecolor=blue,linkcolor=blue,urlcolor=blue,citecolor=blue]{hyperref}
\usepackage{extarrows}
\usepackage{cite}
\usepackage{latexsym,bm}
\usepackage{mathtools}
\evensidemargin=\oddsidemargin\topmargin=-1.5cm

\newtheorem{thm}{Theorem}[section]

\newtheorem{claim}{Claim}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{cor}{Corollary}[section]

\newtheorem{conj}{Conjecture}[section]
\theoremstyle{definition}

\addtocounter{section}{0}

\begin{document}
\title{A resolution of two conjectures of Byrne et al.\\
on rainbow Tur\'an numbers of brooms\footnote{Supported by the National Natural Science Foundation of China
{(No. 12371361)} and Distinguished Youth Foundation of Henan Province {(No. 242300421045)}.}}
\author{{\bf  Meng Chen}, {\bf Ruifang Liu\thanks{Corresponding author.
E-mail addresses: cm4234635@163.com (M. Chen), rfliu@zzu.edu.cn (R. Liu).}}\\
{\footnotesize School of Mathematics and Statistics, Zhengzhou University, Zhengzhou, Henan 450001, China} }
\date{}

\maketitle
{\flushleft\large\bf Abstract}
Let $B_{t,3}$ be the broom obtained by adding $t-3$ pendant edges at one endvertex of a path of length three. The rainbow Tur\'an number $\operatorname{ex}^{*}(n,B_{t,3})$ is the maximum number of edges in a properly edge-colored graph of order $n$ containing no rainbow copy of $B_{t,3}$. Johnston and Rombach proved that $\operatorname{ex}^{*}(n,B_{t,3})=(t+1)n/2+O(1)$ when $t+2$ is a power of two. Subsequently, Byrne et al. showed that $\operatorname{ex}^{*}(n,B_{t,3})=tn/2+O(1)$ when $t$ is odd, a power of two or of the form $3^{2s}-1$ for some positive integer $s$. They conjectured that $\operatorname{ex}^{*}(n,B_{t,3})=tn/2+O(1)$ whenever $t+2$ is not a power of two, or at least that $\operatorname{ex}^{*}(n,B_{t,3})=tn/2+O(1)$ whenever $t\not\equiv2\pmod4$. In this paper, we settle all the remaining cases and determine $\operatorname{ex}^{*}(n,B_{t,3})$ up to an additive constant for every fixed $t\geq3$. We confirm the weaker conjecture and disprove the stronger one by determining precisely the infinitely many values of $t$ for which it fails. A key ingredient of our proof is the connection between commuting permutations and Steiner triple systems. We exploit this connection to bound the number of universal vertices in dense components and to construct extremal graphs in the exceptional cases. Furthermore, we characterize all graphs attaining the corresponding linear upper bound for $t\equiv2\pmod4$.
\begin{flushleft}
\end{flushleft}
\section{Introduction}
All graphs considered in this paper are finite, simple and undirected. For a graph $G$, let $V(G)$ and $E(G)$ denote its vertex set and edge set, respectively, and write $e(G)=|E(G)|$. We denote by $K_n$ and $P_n$ the complete graph and the path of order $n$, respectively. For a vertex $v$ of a graph $G$, let $N_G(v)$ and $d_G(v)$ denote the neighborhood and the degree of $v$, respectively. Denote by $\delta(G)$, $\Delta(G)$ and $\overline d(G)$ the minimum degree, the maximum degree and the average degree of $G$, respectively. The subscript $G$ is suppressed when the context is clear. A vertex is called \emph{universal} if it is adjacent to all the other vertices of the graph.

An edge-coloring of a graph is \emph{proper} if any two adjacent edges receive distinct colors. A subgraph is \emph{rainbow} if its edges have pairwise distinct colors. Keevash et al.~\cite{KMSV} introduced the \emph{rainbow Tur\'an number} of a graph $F$, denoted by $\operatorname{ex}^{*}(n,F)$, as the maximum number of edges in a graph of order $n$ that admits a proper edge-coloring with no rainbow copy of $F$. Every star in a properly edge-colored graph is rainbow, whereas two nonadjacent edges of a path may have the same color. For results on paths and forests of stars, see Johnston, Palmer and Sarkar~\cite{JPS} and Halfpap~\cite{Halfpap}.

A \emph{broom} $B_{t,\ell}$ is obtained from a path of length $\ell$, called the \emph{handle}, by adding $t-\ell$ pendant edges at one endvertex, where $t\geq\ell\geq2$. Brooms are caterpillars and hence fall within the scope of the upper bound of Bednar and Bushaw~\cite{BB}. Johnston and Rombach~\cite{JR} studied brooms with handles of length two. Halfpap~\cite{Halfpap2} later corrected the values for $t=2$ and $t=4$.

We consider $B_{t,3}$. A rainbow path $vxyz$ extends to a rainbow $B_{t,3}$ at $v$ precisely when at least $t-3$ edges from $v$ to vertices outside the path avoid the colors of $xy$ and $yz$. Throughout, $t$ is fixed as $n\to\infty$, and the implicit constants may depend on $t$. Johnston and Rombach~\cite[Lemmas~4.2 and~4.3]{JR} proved that
$$\operatorname{ex}^{*}(n,B_{t,3})\leq\frac{t+1}{2}n+O(1)$$
for $t\geq5$, and that this bound is sharp up to an additive constant whenever $t+2=2^s$ for some integer $s\geq3$. They took disjoint copies of $K_{t+2}$, labeled the vertices of each copy by the vectors of $\mathbb F_2^s$ and colored each edge by the sum of its endvertices' labels. Byrne et al.~\cite{BGHMP} improved this bound whenever $t+2$ is not a power of two. For odd $t\geq3$, they proved that
\begin{eqnarray}\label{eq:conjecture}
 \operatorname{ex}^{*}(n,B_{t,3})=\frac{t}{2}n+O(1).
\end{eqnarray}
For even $t$ such that $t+2$ is not a power of two, they obtained
$$ \frac{t-1}{2}n-O(1)\leq\operatorname{ex}^{*}(n,B_{t,3}) \leq\left(\frac{t+1}{2}-\frac{1}{t+2}\right)n.$$
When $4\mid t$, they improved the upper bound to $tn/2+O(1)$. They also constructed proper edge-colorings of $K_{t,t}$ for $t=2^s$ and of $K_{t+1}$ for $t=3^s-1$, where $s\geq2$, avoiding a rainbow $B_{t,3}$. Both constructions give the lower bound $tn/2-O(1)$. Since $4\mid(3^s-1)$ if and only if $s$ is even, these results establish \eqref{eq:conjecture} whenever $t$ is a power of two or $t=3^{2s}-1$ for some positive integer $s$. Based on these results, Byrne et al.~\cite{BGHMP} suggested the following two extensions of \eqref{eq:conjecture}.

\begin{conj}[Strong form]\label{conj:strong}
Let $t\geq3$ be an integer such that $t+2$ is not a power of two. Then
$$\operatorname{ex}^{*}(n,B_{t,3})=\frac{t}{2}n+O(1).$$
\end{conj}

\begin{conj}[Weak form]\label{conj:weak}
Let $t\geq3$ be an integer such that $t\not\equiv2\pmod4$. Then
$$\operatorname{ex}^{*}(n,B_{t,3})=\frac{t}{2}n+O(1).$$
\end{conj}

If $t\not\equiv2\pmod4$, then $t+2\geq5$ is not divisible by four and hence cannot be a power of two. Thus Conjecture~\ref{conj:strong} implies Conjecture~\ref{conj:weak}. To prove the latter, it suffices to establish the lower bound $tn/2-O(1)$ for $t\equiv0\pmod4$. Conjecture~\ref{conj:strong} also covers the case where $t\equiv2\pmod4$ and $t+2$ is not a power of two. The smallest such value is $t=10$. For odd $t$, a decomposition of $K_{t+1}$ into $t$ perfect matchings gives a proper edge-coloring with no rainbow $B_{t,3}$. This construction does not extend to $t=10$, since Byrne et al.~\cite{BGHMP} proved that every proper edge-coloring of $K_{11}$ contains a rainbow $B_{10,3}$.

In this paper, we settle both conjectures by determining $\operatorname{ex}^{*}(n,B_{t,3})$ up to an additive constant for every fixed $t\geq3$. Let $N=t+2=2^br$, where $b$ is a nonnegative integer and $r$ is odd. Define
\begin{eqnarray}\label{eq:s}
 s_t=\begin{cases}
 N, & r=1,\\
 2^{b-1}, & r>1,\ b\geq2\ \text{and}\ 3\nmid r,\\
 0, & \text{otherwise},
 \end{cases}
 \qquad
 \alpha_t=\frac{t}{2}+\frac{s_t}{2N}.
\end{eqnarray}

\begin{thm}\label{thm:main}
Let $t\geq3$ be an integer. Then $\operatorname{ex}^{*}(n,B_{t,3})\leq\alpha_t n$ for every positive integer $n$. Moreover, as $n\to\infty$,
$$
 \operatorname{ex}^{*}(n,B_{t,3})=
 \begin{cases}
 \displaystyle\frac{t+1}{2}n+O(1),&r=1,\\[4pt]
 \displaystyle\left(\frac{t}{2}+\frac{1}{4r}\right)n+O(1), &r>1,\ b\geq2\ \text{and}\ 3\nmid r,\\[4pt]
 \displaystyle\frac{t}{2}n+O(1),&\text{otherwise}.
 \end{cases}
$$
\end{thm}

If $t\not\equiv2\pmod4$, then $b\leq1$ and $r>1$. Hence Theorem~\ref{thm:main} confirms Conjecture~\ref{conj:weak}. Among the integers $t$ for which $t+2$ is not a power of two, the formula in Conjecture~\ref{conj:strong} fails precisely when $4\mid(t+2)$ and $3\nmid(t+2)$. Taking $r=5$ and $b\geq2$ gives infinitely many counterexamples. The smallest is $t=18$.

Byrne et al.~\cite{BGHMP} also considered the uniqueness of extremal graphs. For $t=8$, their constructions using $K_{8,8}$ and $K_9$ give nonisomorphic extremal graphs whenever \mbox{$144\mid n$}. On the other hand, they observed that if $r=1$ and $N\mid n$, the unique extremal graph is the disjoint union of $n/N$ copies of $K_N$. We extend this uniqueness result to all $t\equiv2\pmod4$ whenever the linear upper bound is attained.

For $t\equiv2\pmod4$, let $H_t$ be the graph obtained from $K_N$ by deleting a matching of size $(N-s_t)/2$. Exactly $s_t$ vertices of $H_t$ have degree $t+1$ and the others have degree $t$, so $e(H_t)=\alpha_t N$. For a positive integer $k$, let $kH_t$ denote the disjoint union of $k$ copies of $H_t$.

\begin{thm}\label{thm:eq}
Let $t\geq6$ be an integer with $t\equiv2\pmod4$. If $G$ is a graph of order $n$ admitting a proper edge-coloring with no rainbow copy of $B_{t,3}$, then
$$e(G)\leq\alpha_t n,$$
with equality if and only if $N\mid n$ and $G\cong(n/N)H_t$.
\end{thm}

Since $H_t$ admits the required coloring (see Lemma~\ref{lem:sharp}), the upper bound is attained precisely when $N\mid n$. The following two cases illustrate the different outcomes of Conjecture~\ref{conj:strong}.

\begin{cor}\label{cor:examples}
For every positive integer $n$, the following statements hold.
\begin{itemize}
 \item[{\rm (i)}] $\operatorname{ex}^{*}(n,B_{10,3})\leq5n$, with equality if and only if $12\mid n$.
 \item[{\rm (ii)}] $\operatorname{ex}^{*}(n,B_{18,3})\leq181n/20$, with equality if and only if $20\mid n$.
\end{itemize}
In each case the extremal graph attaining equality is unique up to isomorphism.
\end{cor}

In particular, $H_{10}$ is obtained from $K_{12}$ by deleting a perfect matching. Thus $H_{10}$ is a $10$-regular graph with $60$ edges. In contrast, deleting nine independent edges from $K_{20}$ gives $H_{18}$ with $181$ edges. Consequently, $\operatorname{ex}^{*}(20k,B_{18,3})-9(20k)=k$ for every positive integer $k$, so the discrepancy in Conjecture~\ref{conj:strong} is unbounded.

In Section~\ref{sec:pre}, we establish the structural results used in the proofs. In Section~\ref{sec:proofs}, we give the constructions and prove our main results. In Section~\ref{sec:end}, we discuss the error term in Theorem~\ref{thm:main}.
\section{Preliminaries}\label{sec:pre}
Let $c$ be a proper edge-coloring of $G$. For $v\in V(G)$, let $C(v)$ denote the set of colors on the edges incident with $v$. To decide whether a rainbow path $P=vxyz$ can be extended to a rainbow $B_{t,3}$ by adding edges at $v$, let
$$
 A(P)=N(v)\setminus\{x,y,z\},\qquad
 R(P)=\{c(xy),c(yz)\}\cap\{c(vw)\mid w\in A(P)\}.
$$
All edges from $v$ to $A(P)$ have distinct colors, and none of these colors coincides with $c(vx)$. Exactly $|R(P)|$ of them take a color from the set $\{c(xy),c(yz)\}$. Hence $G$ contains no rainbow $B_{t,3}$ if and only if
\begin{eqnarray}\label{eq:handle}
 |A(P)|-|R(P)|\leq t-4
\end{eqnarray}
for every ordered rainbow path $P=vxyz$. For $t=3$, this condition means that there is no rainbow path of length three.

We shall use two consequences of properness. If $c(yz)\in C(v)$, then it cannot occur on $vy$ or $vz$, and it differs from $c(vx)$ since $P$ is rainbow. Thus $c(yz)\in R(P)$. Similarly, if $c(xy)\in C(v)$, then $c(xy)\in R(P)$ unless $vz\in E(G)$ and $c(vz)=c(xy)$.

We first recall a result of Byrne et al.~\cite{BGHMP} on the colors of the edges of a $4$-cycle.

\begin{lemma}[Byrne et al. \cite{BGHMP}]\label{lem:c4}
Let $t\geq3$ and let $G$ be a properly edge-colored graph with no rainbow $B_{t,3}$. If $vxyzv$ is a cycle with $|N(v)\setminus\{x,y,z\}|\geq t-2$, then the cycle is either bichromatic or rainbow. In the latter case, $\{c(xy),c(yz)\}\subseteq C(v)$.
\end{lemma}

The following lemma extends the argument of Byrne et al.~\cite{BGHMP}. We shall use (i) to characterize the graphs attaining equality in Theorem~\ref{thm:eq} and (ii) to bound the number of edges in a component of average degree greater than $t$.

\begin{lemma}\label{lem:order}
Let $t\geq6$ be even and let $G$ be a connected properly edge-colored graph containing no rainbow $B_{t,3}$.
\begin{itemize}
 \item[\textup{(i)}] If $\delta(G)\geq4$ and $\Delta(G)\geq t+1$, then $G$ has order $N$ and each vertex of degree at least $t+1$ is universal.
 \item[\textup{(ii)}] If $\overline d(G)>t$, then $G$ has order $N$, $\delta(G)\geq t/2+1$ and at least two universal vertices.
\end{itemize}
\end{lemma}
\begin{proof}
(i) Let $v$ be a vertex of degree at least $t+1$. If $v$ is not universal, then, by the connectedness of $G$, there exists a path $vxy$ with $vy\notin E(G)$. Since $d(y)\geq4$, we can choose $z\in N(y)\setminus\{x\}$ such that $c(yz)\neq c(vx)$. Then $P=vxyz$ is a rainbow path with $|A(P)|\geq d(v)-2\geq t-1$. As $|R(P)|\leq2$, this contradicts \eqref{eq:handle}.

Thus $v$ is universal. If $d(v)\geq t+2$, take a path $vxy$ and choose $z\in N(y)\setminus\{v,x\}$ such that $c(yz)\neq c(vx)$. Such a vertex exists since $d(y)\geq4$. Now $P=vxyz$ is rainbow with $|A(P)|=d(v)-3\geq t-1$, a contradiction. Hence $d(v)=t+1$ and $|V(G)|=N$.

(ii) Starting with $G$, we successively delete vertices of degree at most $t/2$ as long as possible. Since $2e(G)>t|V(G)|$ and each deletion removes at most $t/2$ edges, the resulting graph $G'$ satisfies $2e(G')>t|V(G')|$. Thus $G'$ has a component $D$ with $\overline d(D)>t$. Since $\delta(D)\geq t/2+1\geq4$ and $\Delta(D)\geq t+1$, it follows from (i) that $|V(D)|=N$. Moreover,
\[
 \binom{N}{2}-e(D)<\binom{N}{2}-\frac{Nt}{2}=\frac N2.
\]
Since $N$ is even, at most $N/2-1$ edges are missing from $D$. Their endvertices account for at most $N-2$ vertices, so at least two vertices are universal in $D$.

We show that $D$ is the whole graph. Suppose that $G\neq D$. Since $D$ is an induced subgraph and $G$ is connected, there is an edge $wp$ with $w\in V(D)$ and $p\notin V(D)$. Take a universal vertex $v$ of $D$ different from $w$. As $d_D(w)\geq4$, there exists $a\in N_D(w)\setminus\{v\}$ such that $c(va)\neq c(wp)$. Hence $vawp$ is a rainbow path and $v$ has at least $N-3=t-1$ neighbors outside this path, contrary to \eqref{eq:handle}. Therefore $G=D$.
\end{proof}

Let $D$ be a graph of order $N=t+2$ with $h$ universal vertices. Since each of the remaining vertices has degree at most $t$, we have
\[
 2e(D)\leq h(t+1)+(N-h)t=Nt+h.
\]
In view of Lemma~\ref{lem:order}(ii), to prove the upper bound in Theorem~\ref{thm:main} for $t\equiv2\pmod4$, it suffices to show that $h\leq s_t$ for each component $D$ of average degree greater than $t$. For the equality case in Theorem~\ref{thm:eq}, we shall also need this bound when $e(D)=Nt/2$.

To bound the number of universal vertices, we shall make use of Steiner triple systems. A \emph{Steiner triple system} of order $w$ is a family of three-element subsets of a set of $w$ points such that every pair of distinct points belongs to exactly one triple. We allow the empty family on one point.

\begin{lemma}[Kirkman \cite{Kirkman}]\label{lem:kirkman}
For a positive integer $w$, a Steiner triple system of order $w$ exists if and only if $w\equiv1$ or $3\pmod6$.
\end{lemma}

We describe a relation between Steiner triple systems and permutations that will be used in both the upper bound and the construction. Let $I$ be a finite set containing an element $0$. Suppose that for each $i\in I$ there is a permutation $F_i$ of $I$ such that
\begin{equation}\label{eq:system}
 F_0=\mathrm{id},\quad F_i(0)=i,\quad F_i^2=\mathrm{id},\quad F_i(j)=F_j(i)
 \quad\text{for all } i,j\in I,
\end{equation}
where $\mathrm{id}$ denotes the identity permutation. For distinct nonzero $i,j$, let $k=F_i(j)$. Since $F_i$ interchanges $0$ and $i$, we have $k\notin\{0,i\}$. Also, $k=F_j(i)\neq F_j(0)=j$. Now $F_i(k)=j$ and $F_j(k)=i$. Thus any two elements of $\{i,j,k\}$ determine the third by the same rule. Consequently, if $|I|>1$, the distinct triples $\{i,j,F_i(j)\}$ form a Steiner triple system on $I\setminus\{0\}$.

Conversely, adjoin an element $0$ to the point set of a Steiner triple system. For distinct nonzero $i,j$, let $F_i(j)$ be the third point of the triple containing $i,j$. Setting $F_i(i)=0$ and $F_i(0)=F_0(i)=i$ gives \eqref{eq:system}.

The next lemma bounds the number of universal vertices in terms of $s_t$ defined in \eqref{eq:s}.

\begin{lemma}\label{lem:orbit}
Let $t\geq6$ be an integer with $t\equiv2\pmod4$ and let $G$ be a properly edge-colored graph of order $N=t+2$ containing no rainbow copy of $B_{t,3}$. If $\delta(G)\geq3$ and $e(G)\geq Nt/2$, then $G$ has at most $s_t$ universal vertices.
\end{lemma}
\begin{proof}
Let $V=V(G)$, $U=\{x\in V\mid d(x)=N-1\}$ and $W=\{x\in V\mid d(x)\geq N-2\}$. Write $h=|U|$ and $z=|V\setminus W|$. Recall that $N=2^br$, where $b\geq2$ and $r$ is odd. If $h=0$ or $r=1$, then $h\leq s_t$ by \eqref{eq:s}. Hence we may assume that $h\geq1$ and $r>1$.

In the complement of $G$, each vertex of $W\setminus U$ has degree one and each vertex of $V\setminus W$ has degree at least two. Hence
\[
 N-h+z=|W\setminus U|+2z\leq\sum_{x\in V}(N-1-d(x))=N(N-1)-2e(G)\leq N.
\]
It follows that
\begin{equation}\label{eq:deficiency}
 z\leq h.
\end{equation}

Fix $u\in U$ and put $X=V\setminus\{u\}$. Relabel the colors at $u$ so that $c(ux)=x$ for each $x\in X$. We claim that every edge of $G$ has its color in $X$. Let $xy\in E(G[X])$. Since $\delta(G)\geq3$, there exists a vertex $w\in N(y)\setminus\{u,x\}$. As $u$ has $N-4=t-2$ neighbors outside the cycle $uxywu$, Lemma~\ref{lem:c4} applies. If the cycle is bichromatic, then $c(xy)=c(uw)=w$. If it is rainbow, then $c(xy)\in C(u)=X$ by the same lemma. This proves the claim.

\smallskip
\noindent{\bf Case 1.} $1\leq h\leq2$.\par\nobreak

\smallskip
If $3\nmid r$, then $h\leq2\leq2^{b-1}=s_t$. Suppose that $3\mid r$. We shall show that the family $\mathcal T$ of distinct triples
\[
 \{x,y,c(xy)\},\qquad xy\in E(G[X]),
\]
forms a Steiner triple system on $X$. By properness, $c(xy)$ differs from both $c(ux)=x$ and $c(uy)=y$. Hence each triple consists of three distinct elements of $X$.

For distinct $x,y\in X$, let $m(x,y)$ denote the number of triples in $\mathcal T$ containing both $x$ and $y$. For each $x\in X$, we have
\begin{equation}\label{eq:parity}
 \sum_{y\in X\setminus\{x\}}m(x,y)=2|\{T\in\mathcal T\mid x\in T\}|.
\end{equation}
Since $N$ is even, if all but one of the $N-2$ summands are equal to one, then the remaining summand is odd.

First suppose that $xy\in E(G)$. Then $\{x,y,c(xy)\}\in\mathcal T$. If a triple containing $x$ and $y$ arises from another edge, then $c(xw)=y$ or $c(yw)=x$ for some $w\in X\setminus\{x,y\}$. In the former case, $c(xw)=c(uy)$, so the cycle $uyxwu$ is bichromatic by Lemma~\ref{lem:c4}. It follows that $c(xy)=c(uw)=w$. The latter case is analogous. Thus every such edge gives the same triple and $m(x,y)=1$.

Next suppose that $xy\notin E(G)$ and at least one of $x,y$, say $x$, belongs to $W$. Then $y$ is the only nonneighbor of $x$ distinct from $x$. If $\{x,y,w\}\in\mathcal T$, then $xw\in E(G)$, and the uniqueness just proved for the pair $x,w$ implies that $c(xw)=y$. By properness there is at most one such $w$. All the other $N-3$ summands in \eqref{eq:parity} are equal to one, so $m(x,y)$ is odd. Hence $m(x,y)=1$.

Finally, suppose that $xy\notin E(G)$ and $x,y\notin W$. By \eqref{eq:deficiency}, $z\leq h\leq2$, so every vertex of $X\setminus\{x,y\}$ belongs to $W$. Each triple containing $x$ and $y$ arises from an edge $xw$ of color $y$ or an edge $yw$ of color $x$. There is at most one edge of each type, whence $m(x,y)\leq2$. By the preceding two paragraphs, $m(x,w)=1$ for every $w\in X\setminus\{x,y\}$. Again \eqref{eq:parity} gives $m(x,y)=1$.

Thus $\mathcal T$ is a Steiner triple system of order $N-1$. Since $3\mid r$ and $N$ is even, we have $N-1\equiv5\pmod6$, contrary to Lemma~\ref{lem:kirkman}.

\smallskip
\noindent{\bf Case 2.} $h\geq3$.\par\nobreak

\smallskip
For each $x\in W$, define $L_x(x)=u$ and $L_x(y)=c(xy)$ for $y\in N(x)$. If $x$ has a nonneighbor $y\neq x$, then $d(x)=N-2$ and we let $L_x(y)$ be the unique element of $X\setminus C(x)$. Thus $L_x$ is a permutation of $V$. Clearly, $L_u=\mathrm{id}$ and $L_x(u)=x$. For $x,y\in W$, we have $L_x(y)=L_y(x)$ whenever $x=y$ or $xy\in E(G)$. We do not assume this identity for a missing edge.

\begin{claim}\label{cl:commute}
For every $x\in W$ and $q\in U$, we have $L_x^2=\mathrm{id}$ and $L_xL_q=L_qL_x$.
\end{claim}
\begin{proof}
We first show that $\pi=L_q^{-1}L_x$ satisfies $\pi^2=\mathrm{id}$, where the rightmost permutation acts first. This is clear if $x=q$. Suppose that $x\neq q$. Since $L_x(q)=L_q(x)$ and $L_x(x)=L_q(q)=u$, the permutation $\pi$ interchanges $x$ and $q$.

Suppose that $\pi$ has a cycle of length at least three. This cycle avoids $x$ and $q$. Since $x$ has at most one nonneighbor distinct from itself, there are two consecutive vertices $y$ and $w=\pi(y)$ on the cycle which are both adjacent to $x$. Then $c(xy)=L_x(y)=L_q(w)=c(qw)$. As $q$ is universal, Lemma~\ref{lem:c4} applied at $q$ shows that the cycle $qyxwq$ is bichromatic. Hence $L_x(w)=c(xw)=c(qy)=L_q(y)$, which implies that $\pi(w)=y$, a contradiction.

Thus $(L_q^{-1}L_x)^2=\mathrm{id}$. Taking $q=u$ gives $L_x^2=\mathrm{id}$ for all $x\in W$. Since $U\subseteq W$, we have $L_q^2=\mathrm{id}$ as well. It follows that $L_qL_x=(L_qL_x)^{-1}=L_xL_q$.
\end{proof}

Let $\Gamma$ be the group generated by $\{L_q\mid q\in U\}$. By Claim~\ref{cl:commute}, the generators commute and each has order at most two. Hence $|\Gamma|$ is a power of two. Denote the orbits of $\Gamma$ on $V$ by $O_i$, $i\in I$, where $u\in O_0$. Since $L_q(u)=q$ for each $q\in U$, we have $U\subseteq O_0$.

For each $y\in V$, the $h$ elements $L_q(y)$, $q\in U$, are distinct. Indeed, the edges from $y$ to $U\setminus\{y\}$ have distinct colors, and if $y\in U$, then $L_y(y)=u$ is not an edge color. All these elements lie in the orbit of $y$. By the orbit-stabilizer theorem, we have
\begin{equation}\label{eq:orbits}
 |O_i|\geq h\quad\text{and}\quad |O_i|\ \text{is a power of two for each }i\in I.
\end{equation}

By Claim~\ref{cl:commute}, $L_x$ commutes with every element of $\Gamma$ for each $x\in W$. Thus $L_x(\Gamma y)=\Gamma L_x(y)$ for every $y\in V$. Let $f_x$ be the permutation of $I$ defined by $L_x(O_j)=O_{f_x(j)}$. Then $f_x^2=\mathrm{id}$. If $x\in O_i\cap W$, then $L_x(u)=x$ implies that $f_x(0)=i$. In particular, all orbits meeting $W$ have the same size $s=|O_0|$.

For distinct $i,j\in I$, it follows from \eqref{eq:deficiency} and \eqref{eq:orbits} that
\begin{equation}\label{eq:pairorbits}
 |(O_i\cup O_j)\cap W|\geq |O_i|+|O_j|-z\geq2h-z\geq h\geq3.
\end{equation}

\begin{claim}\label{cl:quotient}
If $x,x'\in O_i\cap W$, then $f_x=f_{x'}$. Moreover, writing $F_i=f_x$ for $x\in O_i\cap W$, we have $F_i(j)=F_j(i)$ whenever both $O_i$ and $O_j$ meet $W$.
\end{claim}
\begin{proof}
Let $x,x'\in O_i\cap W$ and put
\[
 S=\big(V\setminus(N(x)\cup\{x\})\big)\cup\big(V\setminus(N(x')\cup\{x'\})\big).
\]
Then $|S|\leq2$. For any $j\in I$ such that $(O_j\cap W)\setminus S\neq\emptyset$, choose $y\in(O_j\cap W)\setminus S$. We have
\[
 L_x(y)=L_y(x)\quad\text{and}\quad L_{x'}(y)=L_y(x'),
\]
where the identities also hold if $y=x$ or $y=x'$. Since $L_y$ maps $O_i$ onto $O_{f_y(i)}$, we obtain $f_x(j)=f_y(i)=f_{x'}(j)$. By \eqref{eq:pairorbits}, at most one index $j$ fails to admit such a choice of $y$. As $f_x$ and $f_{x'}$ are permutations of $I$, they agree on this index as well.

Now suppose that $i\neq j$ and both $O_i$ and $O_j$ meet $W$. By \eqref{eq:pairorbits}, at least one of $O_i\cap W$ and $O_j\cap W$ has at least two vertices. Since each vertex of $W$ has at most one nonneighbor distinct from itself, there are adjacent vertices $x\in O_i\cap W$ and $y\in O_j\cap W$. Thus $L_x(y)=L_y(x)$, which gives $F_i(j)=F_j(i)$.
\end{proof}

For every $i$ such that $O_i$ meets $W$, we now have $F_i(0)=i$ and $F_i^2=\mathrm{id}$. Moreover, $F_0=f_u=\mathrm{id}$. If all orbits meet $W$, then they all have size $s$ and the permutations $F_i$, $i\in I$, satisfy \eqref{eq:system} by Claim~\ref{cl:quotient}.

Suppose that $O_a\cap W=\emptyset$ for some $a\in I$. By \eqref{eq:deficiency} and \eqref{eq:orbits},
\[
 h\leq |O_a|\leq z\leq h.
\]
Hence $O_a=V\setminus W$ and $|O_a|=h$. All the other orbits have size $s$. For any $y\in O_a$, the $h$ distinct colors $c(qy)=L_q(y)$, $q\in U$, belong to $O_a$ and therefore exhaust $O_a$. If $x\in W\setminus U$, then $x$ has a neighbor $y\in O_a$ since $|O_a|=h\geq3$. By properness, $L_x(y)=c(xy)$ differs from all the colors $c(qy)$, $q\in U$. Consequently,
\begin{equation}\label{eq:move}
 L_x(O_a)\neq O_a\qquad\text{for every }x\in W\setminus U.
\end{equation}

If $s>h$, then $O_a$ is the unique orbit of size $h$. Choose $x\in O_0\setminus U$. Since $O_0\subseteq W$ and $L_x$ maps each orbit onto an orbit of the same size, we have $L_x(O_a)=O_a$, contrary to \eqref{eq:move}. Thus $s=h$, $O_0=U$ and all orbits have size $s$. For $i\in I\setminus\{0,a\}$, we have $O_i\subseteq W\setminus U$, so $F_i(a)\neq a$ by \eqref{eq:move}.

It remains to define $F_a$. Let
\[
 F_a(0)=a,\qquad F_a(a)=0,\qquad F_a(i)=F_i(a)\quad\text{for }i\in I\setminus\{0,a\}.
\]
For such an $i$, put $j=F_i(a)$. Since $F_i$ interchanges $0$ and $i$ and does not fix $a$, we have $j\notin\{0,i,a\}$. By Claim~\ref{cl:quotient} and $F_i^2=\mathrm{id}$, we have $F_j(i)=F_i(j)=a$. Hence $F_a(j)=F_j(a)=i$. This proves that $F_a^2=\mathrm{id}$, so $F_a$ is a permutation of $I$. Also $F_a(0)=a=F_0(a)$. Thus the extended family satisfies \eqref{eq:system}.

In either case, $N=s|I|$ and the permutations $F_i$, $i\in I$, satisfy \eqref{eq:system}. Since $r>1$ and $s$ is a power of two, we have $|I|>1$. Hence there exists a Steiner triple system on $I\setminus\{0\}$. By Lemma~\ref{lem:kirkman},
\[
 |I|\equiv2\ \text{or}\ 4\pmod6.
\]
It follows that $3\nmid N$ and $2s\mid N$. Since $N=2^br$ and $s$ is a power of two, we obtain $3\nmid r$ and $h\leq s\leq2^{b-1}=s_t$. This completes the proof.
\end{proof}

\section{Concluding remarks}\label{sec:end}

For $t=18$, the construction in Lemma~\ref{lem:sharp} has a particularly simple description using the affine plane of order three. Take $I=\mathbb F_3^2\cup\{\infty\}$, where $\infty$ plays the role of the identity. For distinct $i,j\in\mathbb F_3^2$, the third point on the line through $i$ and $j$ is $-i-j$. Define $i*j=-i-j$ for such $i,j$, $i*i=\infty$ for $i\in I$ and $i*\infty=\infty*i=i$. On $I\times\mathbb F_2$, color the edge joining $(i,a)$ and $(j,b)$ by $(i*j,a+b)$. Delete the nine edges joining $(i,0)$ and $(i,1)$ for $i\in\mathbb F_3^2$. This gives the required coloring of $H_{18}$, with the two vertices indexed by $\infty$ universal. By Corollary~\ref{cor:examples}, for every positive integer $k$,
\[
 \operatorname{ex}^{*}(20k,B_{18,3})=181k=9(20k)+k.
\]
Thus the difference between $\operatorname{ex}^{*}(n,B_{18,3})$ and $9n$ is unbounded.

The constructions also give information on the error term in Theorem~\ref{thm:main}. Let $J_t$ and $L$ be as in its proof. For fixed $t\geq3$, define
\[
 d_t(n)=\alpha_t n-\operatorname{ex}^{*}(n,B_{t,3}).
\]
Since we may add a disjoint copy of $J_t$ to an extremal graph of order $n$, we have
\[
 \operatorname{ex}^{*}(n+L,B_{t,3})\geq\operatorname{ex}^{*}(n,B_{t,3})+\alpha_t L.
\]
Hence $d_t(n+L)\leq d_t(n)$. By Theorem~\ref{thm:main}, $d_t(n)\geq0$. Since $\alpha_t L=e(J_t)$ is an integer, each strict decrease along a residue class modulo $L$ is at least one. Thus $d_t(n)$ is eventually constant on each residue class modulo $L$.

When $s_t>0$, we have $L=N$, and an explicit bound on $n$ can be given. Indeed, if
\[
 n>\frac{\alpha_t(N-1)}{\alpha_t-t/2},
\]
then \eqref{eq:lower} gives $\operatorname{ex}^{*}(n,B_{t,3})>tn/2$. An extremal graph therefore has a component of average degree greater than $t$. By Lemma~\ref{lem:order}(ii), this component has order $N$. It has exactly $\alpha_t N$ edges, since otherwise replacing it by $H_t$ would increase the number of edges. Removing this component gives $\operatorname{ex}^{*}(n,B_{t,3})\leq\operatorname{ex}^{*}(n-N,B_{t,3})+\alpha_t N$. Conversely, adjoining a disjoint copy of $H_t$ gives the reverse inequality. Therefore
\[
 \operatorname{ex}^{*}(n,B_{t,3})=\operatorname{ex}^{*}(n-N,B_{t,3})+\alpha_t N.
\]
When $s_t=0$, this argument does not apply, since every component has average degree at most $t$. In particular, for $t=10$, we have $L=12$ and $d_{10}(n)=0$ if and only if $12\mid n$ by Corollary~\ref{cor:examples}. It would be interesting to determine the eventual value of $5n-\operatorname{ex}^{*}(n,B_{10,3})$ in each of the other eleven residue classes modulo $12$.
\section{Proofs of the main results}\label{sec:proofs}

We first construct a $t$-regular graph for every $t\geq3$. This gives the required lower bound when $s_t=0$. For $s_t>0$, we shall use $H_t$, which has exactly $s_t$ vertices of degree $t+1$.

Let $p=2^a$ be the largest power of two dividing $t$, and let $q=t/p+1$. Since $t/p$ is odd, $q$ is even. Denote by $G_t$ the complete $q$-partite graph with $p$ vertices in each part. Each vertex has degree $p(q-1)=t$, and $G_t$ has order $pq=t+p$.

\begin{lemma}\label{lem:base}
For every integer $t\geq3$, $G_t$ admits a proper edge-coloring with no rainbow copy of $B_{t,3}$.
\end{lemma}
\begin{proof}
We use a proper edge-coloring $\varphi$ of $K_q$ with $q-1$ colors. For $q=2$, we use one color. For $q\geq4$, label the vertices by $\{\infty\}\cup\mathbb Z_{q-1}$ and define $\varphi(\infty i)=i$ and $\varphi(ij)=(i+j)/2$ for distinct $i,j\in\mathbb Z_{q-1}$. Since $q-1$ is odd, division by two is well defined modulo $q-1$. For each fixed $i$, the colors $(i+j)/2$ with $j\neq i$ run through all the residues except $i$. Hence $\varphi$ is proper.

Index the parts of $G_t$ by the vertices of $K_q$. Label the vertices in part $i$ by $(i,A)$, where $A\in\mathbb F_2^a$ and $\mathbb F_2^0=\{\mathbf 0\}$. For $i\neq j$, define
\[
 c\big((i,A)(j,B)\big)=(\varphi(ij),A+B).
\]
At a fixed vertex $(i,A)$, the first coordinate of the color determines $j$, and the second determines $B$. Thus every vertex is incident with exactly one edge of each of the $p(q-1)=t$ colors.

Let $P=vxyz$ be a rainbow path in $G_t$. Since $y$ and $z$ are adjacent, at most one of them lies in the same part as $v$. If both belong to $N(v)$, then $|A(P)|=t-3$ and $c(yz)\in R(P)$. If $z$ lies in the same part as $v$, then $|A(P)|=t-2$ and $vz\notin E(G_t)$, so both $c(xy)$ and $c(yz)$ belong to $R(P)$.

It remains to consider the case in which $y$ and $v$ are in the same part. Write $v=(i,A)$, $x=(j,B)$, $y=(i,C)$ and $z=(k,D)$. If $c(xy)=c(vz)$, then $\varphi(ij)=\varphi(ik)$ and $B+C=A+D$. This implies $j=k$ and $A+B=C+D$, whence $c(vx)=c(yz)$, a contradiction. Thus $|A(P)|=t-2$ and $|R(P)|=2$. In all cases \eqref{eq:handle} holds, as desired.
\end{proof}

For $t\equiv2\pmod4$, we next show that $H_t$ admits a proper edge-coloring with no rainbow copy of $B_{t,3}$. The case $s_t=0$ follows from Lemma~\ref{lem:base}. For $s_t=N$, we use the coloring of Johnston and Rombach~\cite{JR}. For $0<s_t<N$, we use a Steiner triple system of order $2r-1$ to construct a coloring on $2r$ classes of size $2^{b-1}$.

\begin{lemma}\label{lem:sharp}
Let $t\geq6$ and $t\equiv2\pmod4$. Then $H_t$ admits a proper edge-coloring with no rainbow copy of $B_{t,3}$.
\end{lemma}
\begin{proof}
Since $t\equiv2\pmod4$, we have $p=2$ and $b\geq2$. If $3\mid r$, then $s_t=0$ and both $H_t$ and $G_t$ are obtained from $K_N$ by deleting a perfect matching. The assertion follows from Lemma~\ref{lem:base}.

If $r=1$, then $H_t=K_N$. Label its vertices by the vectors of $\mathbb F_2^b$ and color each edge $xy$ by $x+y$. This is a proper edge-coloring in which each vertex is incident with every nonzero color. For a rainbow path $P=vxyz$, the equality $x+y=v+z$ would give $v+x=y+z$. Hence $c(xy)\neq c(vz)$ and $|R(P)|=2$. Since $|A(P)|=t-2$, the result follows from \eqref{eq:handle}.

Suppose that $r>1$ and $3\nmid r$. Since $t\equiv2\pmod4$, we have $b\geq2$ and $s_t=2^{b-1}$. Also $2r-1\equiv1$ or $3\pmod6$. By Lemma~\ref{lem:kirkman}, there exists a Steiner triple system of order $2r-1$. Adjoin a new element $0$ to its point set to obtain a set $I$. Let $i*j=F_i(j)$, where the permutations $F_i$ are defined from this system as in \eqref{eq:system}. In particular, $i*i=0$, $i*0=i$, $i*j=j*i$ and $i*(i*j)=j$.

Let $D=\mathbb F_2^{b-1}$ and $V=I\times D$. For $x=(i,A)$ and $y=(j,B)$ in $V$, define
\[
 x\cdot y=(i*j,A+B).
\]
Then $|V|=2r\cdot2^{b-1}=N$, and
\begin{equation}\label{eq:cancel}
 x\cdot y=y\cdot x,\qquad x\cdot x=(0,\mathbf 0),\qquad x\cdot(x\cdot y)=y.
\end{equation}
The last identity shows that, for each $x\in V$, the map $y\mapsto x\cdot y$ is its own inverse. In particular, we may cancel a common factor without assuming associativity. Hence $c(xy)=x\cdot y$ defines a proper edge-coloring of the complete graph on $V$ in which every vertex is incident with all colors in $V\setminus\{(0,\mathbf 0)\}$.

For $A\in D$, let $T_A(i,B)=(i,A+B)$. Addition in $D$ gives
\begin{equation}\label{eq:translate}
 T_A^2=\mathrm{id},\qquad T_A(x)\cdot y=x\cdot T_A(y)=T_A(x\cdot y).
\end{equation}

Fix a nonzero vector $d\in D$ and let $\gamma=(0,d)$ and $T=T_d$. By \eqref{eq:cancel}, the edge of color $\gamma$ at $x$ joins $x$ to $x\cdot\gamma=T(x)$. Let $U=\{0\}\times D$. Delete all edges $xT(x)$ with $x\in V\setminus U$. Since $T$ preserves the first coordinate and is a fixed-point-free involution, these edges form a perfect matching on $V\setminus U$. As $|U|=s_t$, the resulting graph is isomorphic to $H_t$. The vertices in $U$ are universal and each vertex outside $U$ misses precisely the color $\gamma$.

Let $P=vxyz$ be a rainbow path in $H_t$. We verify \eqref{eq:handle} according to whether $v$ is universal.

\smallskip
\noindent{\bf Case 1.} $v\in U$.\par\nobreak

\smallskip
Write $v=(0,A)$. If $c(xy)=c(vz)$, then $x\cdot y=T_A(z)$, and hence $z=T_A(x\cdot y)$. By \eqref{eq:cancel} and \eqref{eq:translate},
\[
 y\cdot z=y\cdot T_A(x\cdot y)=T_A\big(y\cdot(x\cdot y)\big)=T_A(x)=v\cdot x,
\]
contrary to the choice of $P$. Thus $|A(P)|=t-2$ and $|R(P)|=2$.

\smallskip
\noindent{\bf Case 2.} $v\notin U$.\par\nobreak

\smallskip
The only vertex other than $v$ that is nonadjacent to $v$ is $T(v)$. We consider its position relative to $P$.

If $y=T(v)$, then $y\notin U$, so neither $c(xy)$ nor $c(yz)$ is $\gamma$. If $c(xy)=c(vz)$, then
\[
 v\cdot z=x\cdot T(v)=v\cdot T(x).
\]
By \eqref{eq:cancel} and \eqref{eq:translate}, $z=T(x)$ and $y\cdot z=T(v)\cdot T(x)=v\cdot x$, a contradiction. Hence $|A(P)|=t-2$ and $|R(P)|=2$.

If $z=T(v)$, then $z\notin U$, so we have $c(yz)\neq\gamma$. If $c(xy)=\gamma$, then $y=T(x)$ and $y\cdot z=T(x)\cdot T(v)=v\cdot x$, a contradiction. Therefore both colors occur at $v$. As $vz\notin E(H_t)$, we have $|A(P)|=t-2$ and $|R(P)|=2$.

Finally, suppose that $y,z\in N(v)$. Then $|A(P)|=t-3$. If $c(yz)\neq\gamma$, then $c(yz)\in R(P)$. Otherwise $z=T(y)$ and $c(xy)\neq\gamma$. If $c(xy)=c(vz)$, then
\[
 x\cdot y=v\cdot T(y)=T(v)\cdot y,
\]
implying $x=T(v)$. This contradicts $vx\in E(H_t)$. Hence $c(xy)\in R(P)$ when $c(yz)=\gamma$.

Thus \eqref{eq:handle} holds for every rainbow path $P=vxyz$, completing the proof.
\end{proof}

\medskip
\noindent\textbf{Proof of Theorem~\ref{thm:main}.}
Let $G$ be a properly edge-colored graph of order $n$ containing no rainbow copy of $B_{t,3}$. We first prove that $e(G)\leq\alpha_t n$.

Suppose that $t\not\equiv2\pmod4$. Then $t$ is odd or $4\mid t$, and $\alpha_t=t/2$ by \eqref{eq:s}. For any positive integer $k$, take the disjoint union of $k$ copies of $G$ with the given coloring on each copy. Since $B_{t,3}$ is connected, the resulting graph contains no rainbow copy of $B_{t,3}$. By Byrne et al.~\cite[Theorems~1.4 and~1.6]{BGHMP},
\[
 ke(G)\leq\operatorname{ex}^{*}(kn,B_{t,3})\leq\frac{t}{2}kn+O(1)
\]
as $k\to\infty$. Dividing by $k$ and letting $k\to\infty$, we obtain $e(G)\leq tn/2=\alpha_t n$.

Now suppose that $t\equiv2\pmod4$. Then $t\geq6$. Let $D$ be a component of $G$. If $\overline d(D)\leq t$, then $e(D)\leq t|V(D)|/2\leq\alpha_t|V(D)|$. If $\overline d(D)>t$, then Lemma~\ref{lem:order}(ii) gives $|V(D)|=N$ and $\delta(D)\geq t/2+1\geq4$. Since $e(D)>Nt/2$, it follows from Lemma~\ref{lem:orbit} that the number $h$ of universal vertices of $D$ is at most $s_t$. Thus
\begin{equation}\label{eq:upper}
 2e(D)\leq h(t+1)+(N-h)t=Nt+h\leq Nt+s_t=2\alpha_t N.
\end{equation}
Summing over all components of $G$ gives $e(G)\leq\alpha_t n$.

For the lower bound, let $J_t=G_t$ if $s_t=0$ and $J_t=H_t$ if $s_t>0$. Note that $s_t>0$ implies $t\equiv2\pmod4$. Let $L=|V(J_t)|$. By Lemmas~\ref{lem:base} and \ref{lem:sharp}, $J_t$ has a proper edge-coloring with no rainbow $B_{t,3}$, and $e(J_t)=\alpha_t L$. Write $n=kL+j$ with $0\leq j<L$. Taking $k$ disjoint copies of $J_t$ together with $j$ isolated vertices, we obtain
\begin{equation}\label{eq:lower}
 \operatorname{ex}^{*}(n,B_{t,3})\geq k e(J_t)=\alpha_t(n-j)\geq\alpha_t n-\alpha_t(L-1).
\end{equation}
Since $L$ depends only on $t$, the upper bound and \eqref{eq:lower} yield $\operatorname{ex}^{*}(n,B_{t,3})=\alpha_t n+O(1)$. Substituting \eqref{eq:s} gives the asserted formula.\hfill$\square$

\medskip
\noindent\textbf{Proof of Theorem~\ref{thm:eq}.}
Let $t\geq6$ and $t\equiv2\pmod4$. The upper bound follows from Theorem~\ref{thm:main}. If $N\mid n$ and $G\cong(n/N)H_t$, then Lemma~\ref{lem:sharp} gives the desired coloring and $e(G)=\alpha_t n$.

Conversely, suppose that $e(G)=\alpha_t n$. By Theorem~\ref{thm:main}, each component $D$ of $G$ has at most $\alpha_t|V(D)|$ edges. As the sum of these bounds is attained, equality holds for every component. We shall show that $D\cong H_t$. When $s_t>0$, the degree sum determines the complement of $D$. When $s_t=0$, we first show that $D$ is regular and then determine its structure from the coloring.

If $s_t>0$, then $\overline d(D)=2\alpha_t>t$. By Lemma~\ref{lem:order}(ii), $|V(D)|=N$. Equality holds throughout \eqref{eq:upper}, so $D$ has exactly $s_t$ universal vertices and all the remaining vertices have degree $t=N-2$. Hence the complement of $D$ consists of a matching of size $(N-s_t)/2$ and $s_t$ isolated vertices, as required.

Suppose now that $s_t=0$. Since $4\mid N$, it follows from \eqref{eq:s} that $3\mid N$. Consequently, $12\mid N$ and $t\geq10$. Since $e(D)=\alpha_t|V(D)|$, we have $\overline d(D)=t$. For each $v\in V(D)$, the graph $D-v$ inherits a proper edge-coloring containing no rainbow copy of $B_{t,3}$. By Theorem~\ref{thm:main},
\[
 \frac{t}{2}|V(D)|-d_D(v)=e(D-v)\leq\frac{t}{2}\big(|V(D)|-1\big).
\]
Hence $\delta(D)\geq t/2\geq5$. If $\Delta(D)\geq t+1$, then Lemma~\ref{lem:order}(i) shows that $|V(D)|=N$ and $D$ has a universal vertex. In this case $e(D)=Nt/2$, so Lemma~\ref{lem:orbit} implies that $D$ has at most $s_t=0$ universal vertices, a contradiction. Thus $\Delta(D)\leq t$. Since $\overline d(D)=t$, the graph $D$ is $t$-regular.

Fix a proper edge-coloring $c$ of $D$ containing no rainbow copy of $B_{t,3}$. All neighborhoods and color sets below are taken in $D$.

\begin{claim}\label{cl:parts}
$D$ is a complete multipartite graph with all parts of the same size.
\end{claim}
\begin{proof}
Let $v,y$ be two vertices at distance two. We show that $N(v)=N(y)$. Suppose that $Z=N(y)\setminus N(v)\neq\emptyset$ and let $X=N(v)\cap N(y)$. Since $|X|+|Z|=t$, at least one of $X$ and $Z$ has at least two elements. By properness, there exist $x\in X$ and $z\in Z$ such that $c(vx)\neq c(yz)$. Thus $P=vxyz$ is rainbow with $|A(P)|=t-1$, contrary to \eqref{eq:handle}. Thus $N(y)\subseteq N(v)$, and equality follows from regularity.

If $vxyz$ is a shortest path of length three, then $N(v)=N(y)$ implies $vz\in E(D)$, a contradiction. By connectedness, any two distinct nonadjacent vertices have distance two and hence have the same neighborhood. The classes of vertices with equal neighborhoods are therefore the parts of a complete multipartite graph. Since $D$ is regular, the parts have equal size.
\end{proof}

\begin{claim}\label{cl:two}
Each part of $D$ has at most two vertices.
\end{claim}
\begin{proof}
Let $v,y$ be distinct vertices of the same part and let $X=N(v)=N(y)$. We first show that $C(v)=C(y)$. For each $x\in X$, choose $z\in X\setminus\{x\}$ such that $c(yz)\neq c(vx)$. This is possible since $|X|=t\geq10$ and $c$ is proper. Then $P=vxyz$ is rainbow and $|A(P)|=t-2$. By \eqref{eq:handle}, $|R(P)|=2$, whence $c(xy)\in C(v)$. Thus $C(y)\subseteq C(v)$, and equality follows from $|C(y)|=|C(v)|=t$.

For $x,z\in X$ with $c(xy)=c(vz)$, properness gives $x\neq z$. We must have $c(vx)=c(yz)$. Otherwise $P=vxyz$ is rainbow and $|A(P)|=t-2$, whereas $c(xy)\notin R(P)$, contrary to \eqref{eq:handle}.

For each vertex $w$ in the same part as $v$, define the bijection $\sigma_w$ from $X$ to $C(v)$ by $\sigma_w(x)=c(wx)$. If $\sigma_v^{-1}\sigma_y(x)=z$, the preceding argument gives $\sigma_v^{-1}\sigma_y(z)=x$ and $x\neq z$. Thus $\sigma_v^{-1}\sigma_y$ is a fixed-point-free involution. The same conclusion holds for any two distinct vertices of the part.

Suppose that the part contains a third vertex $w$. Let $f=\sigma_v^{-1}\sigma_y$ and $g=\sigma_v^{-1}\sigma_w$. Since $f$, $g$ and $f^{-1}g=\sigma_y^{-1}\sigma_w$ are fixed-point-free involutions, we have $fg=(fg)^{-1}=gf$. The group generated by $f$ and $g$ therefore consists of $\mathrm{id},f,g,fg$. None of its three nonidentity elements fixes a vertex of $X$, so each orbit has size four. It follows that $4$ divides $|X|=t$, contrary to $t\equiv2\pmod4$.
\end{proof}

\begin{claim}\label{cl:complete}
$D$ is not a complete graph.
\end{claim}
\begin{proof}
Suppose that $D=K_{t+1}$. For $v\in V(D)$, let $M_v$ be the set of edges whose colors do not occur at $v$. If $xy,yz\in M_v$, then $P=vxyz$ is rainbow, $|A(P)|=t-3$ and $R(P)=\emptyset$, contrary to \eqref{eq:handle}. Hence $M_v$ is a matching and $|M_v|\leq t/2$.

Since $t+1$ is odd, each color is missing at some vertex. Consequently,
\[
 e(D)\leq\sum_{v\in V(D)}|M_v|\leq\frac{t(t+1)}2=e(D).
\]
Thus each color is missing at exactly one vertex, since an edge is counted once for each vertex missing its color. Each color class is therefore a matching of size $t/2$. Consequently, there are $e(D)/(t/2)=t+1$ colors. Each vertex is incident with $t$ distinct colors and misses exactly one. We may now label each color by the unique vertex at which it is missing.

Let $c(yz)=v$. We assert that $c(vz)=y$. Otherwise $c(vz)$ occurs at $y$, say $c(xy)=c(vz)$. By properness $x\notin\{v,z\}$. Now $P=vxyz$ is rainbow since $c(yz)$ is missing at $v$. Neither $c(xy)$ nor $c(yz)$ belongs to $R(P)$, contrary to \eqref{eq:handle} as $|A(P)|=t-3$. Similarly, $c(vy)=z$. Hence in each triple $\{y,z,c(yz)\}$ the color of the edge joining any two vertices is the third vertex. Every pair therefore belongs to exactly one of the distinct triples. These triples form a Steiner triple system of order $t+1=N-1\equiv5\pmod6$, contrary to Lemma~\ref{lem:kirkman}.
\end{proof}

By Claims~\ref{cl:parts}--\ref{cl:complete}, $D$ is a complete multipartite graph with two vertices in each part. Since $D$ is $t$-regular, it has order $t+2=N$ and its complement is a perfect matching. Thus $D\cong H_t$. This completes the proof of Theorem~\ref{thm:eq}.\hfill$\square$

\medskip
\noindent\textbf{Proof of Corollary~\ref{cor:examples}.}
For $t=10$, we have $N=12$, $s_{10}=0$ and $e(H_{10})=66-6=60$. For $t=18$, we have $N=20$, $s_{18}=2$ and $e(H_{18})=190-9=181$. The result follows from Theorems~\ref{thm:main} and \ref{thm:eq}.\hfill$\square$\par

\vspace{5mm}
\noindent
{\bf Declaration of competing interest}
\vspace{3mm}

The authors declare that they have no known competing financial interests or personal relationships that could have appeared to influence the work reported in this paper.

\vspace{5mm}
\noindent
{\bf Data availability}
\vspace{3mm}

No data was used for the research described in this paper.




\end{document}